\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\usepackage[T1]{fontenc}
\usepackage{amssymb}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Clock rigidity from finite unmarked arrivals on hyperbolic surfaces},pdfauthor={Mark Gladden},pdfsubject={C179 / A62U5-004; Pass B2}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Hh}{\mathbb H}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\newcommand{\abs}[1]{\left|#1\right|}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\arcosh}{arcosh}

\DeclareMathOperator{\spanop}{span}
\title{Clock rigidity from finite unmarked arrivals\\on hyperbolic surfaces}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{27 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Consider the distinct lengths of all geodesic paths between two fixed interior ports on a closed hyperbolic surface of curvature $-1$, recorded by an unknown increasing clock. For each fixed reference surface, almost every port pair has the following property: if a complete interval of a competing surface's arrivals is contained in the reference record, two polynomial clocks of degree at most two must agree when the interval has physical width $26D$ for an orientable competitor, or $50D$ without that restriction, where $D$ bounds the competitor's diameter. The witness consists of thirteen successive windings of one short translation. An adaptive differential argument forces a rational affine relation. The recurrence excludes noninteger rates and nonzero offsets, and a projective boundary argument rules out the remaining wrong integers. Six windings instead give finitely many affine candidates on bounded parameter regions without using differential transcendence. We also obtain a positive, data-dependent rejection tolerance for integer dilations and for prescribed compact families of wrong clocks, and give exact-arithmetic examples with anonymous clutter. At a separate, larger acquisition width, calibrated containment identifies a pointed finite cover. The short clock theorem, the rejection-margin statements and the cover result have analytic proofs. Supplied internal Lean evidence verifies the narrower zero-offset integer-fold obstruction and finite-gate acquisition in its stated quotient model.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Formal evidence and analytic scope are distinguished in Section~\ref{sec:verification}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:introduction}
A source and a receiver remain fixed on a closed negatively curved surface. Their signal contains arrivals from many winding paths, but no path labels, directions or multiplicities. If the recording clock is also unknown, can a different surface and a different clock explain a complete finite portion of the record?

The underlying geometric observable is classical: point-pair orbit displacements are counted in the hyperbolic lattice-point problem, for example in Petridis and Risager~\cite{petridis2017}. Our question concerns the exact set of those displacements and its changes under a clock. It differs from the closed-geodesic length spectrum and from the Laplace spectrum. A length window here may contain many arrivals; a bound on its width is not a bound on the number of recorded peaks.

Two lines of work provide particularly close methodological precedents. Baik, Choi and Kim~\cite{baik2025}, Theorem~1.2, recover hyperbolic structures of a fixed orientable topological type outside a countable union of positive-codimension analytic submanifolds from the full simple closed-geodesic length spectrum. We similarly exploit rigid identities, but vary the ports on each fixed metric and allow an adaptive competing surface and clock. Gkioulekas, Gortler, Theran and Zickler~\cite{gkioulekas2024}, Theorems~3.14 and~3.17, recover generic Euclidean point configurations from unlabeled path or loop measurements under their trilateration and, in the inclusion theorem, rational-rank hypotheses. Their conclusions explicitly retain an integer scale ambiguity. Both anonymous identities and integer alternatives therefore have clear precedents; the measurement and genericity hypotheses differ here.

For paths with boundary endpoints, Le Quellec~\cite[Theorem~4.1]{lequellec2026} proves generic rigidity in a fixed bordered topological type from the entire orthospectrum or simple orthospectrum, counting multiplicities. Those orthogonal arcs differ from our paths between fixed interior ports. Kwakkel~\cite[Theorem~A and Section~2.1]{kwakkel2012hyperbolic} obtains commensurability from focal equivalence; the proof needs only one corresponding pair of tangent planes with an index-preserving homeomorphism, still richer data than our scalar arrivals.

The surface-specific ingredient here is a short winding sequence. Hyperbolic cosines of consecutive powers of a translation have three exponential modes. A common recurrence must hold even though the observer does not know which marks form that sequence. Generic reference data exclude every wrong integer dilation of a sufficiently long such sequence. Four carefully chosen overlapping quartets then reject noninteger rational rates and nonzero offsets. An analytic incidence argument, using Ax's differential theorem~\cite{ax1971}, first reduces a clock comparison with a bounded polynomial monomial support to a rational affine one.

The resulting statements separate three tasks. Exact clock identification uses a hidden thirteen-mark witness in a complete guest interval. An elementary six-mark test gives a finite set of necessary affine alternatives. Interval certificates reject prescribed wrong clocks at positive error without constructing or parametrizing competing surfaces. Geometry recovery requires a separate, longer interval; one-sided containment then gives a finite cover, and suitable two-sided equality gives isometry. No result converts arbitrary missing or unresolved peaks into a complete observation.

We state the clock theorem first, then develop the winding recurrence and the integer obstruction before the analytic reduction. This order makes the geometric part independently usable. The assumptions that support each conclusion, including the limited formal evidence, are recorded explicitly.

\section{Observation model and main result}\label{sec:model}
Let $M=\Gamma\backslash\Hh^2$ be a closed connected smooth hyperbolic surface, with curvature fixed at $-1$. Orientability is imposed only where stated. If $u,v$ lift its two ports, write
\begin{equation}\label{eq:arrivalset}
 \A=\{d(u,\gamma v):\gamma\in\Gamma\}.
\end{equation}
This is a locally finite set of nonnegative real numbers. Multiplicities are discarded. Changing lifts does not change the set, and interchanging the ports does not change it either. A competing surface $N$ has its own deck group, ports and arrival set $\B$; it need not have the same genus.

A clock is a proper strictly increasing real-analytic algebraic function on $[0,\infty)$, analytic locally at zero and with positive derivative everywhere. Its values may have an arbitrary offset. We call such a function a Nash clock. The principal statement concerns polynomials of degree at most two satisfying these conditions. The reference and guest recordings are $P(\A)$ and $Q(\B)$.

For a guest physical interval $I=[t,t+W]$, the one-sided matching premise is
\begin{equation}\label{eq:containment}
 Q(\B\cap I)\subseteq P(\A).
\end{equation}
Every distinct guest arrival in $I$ is included. No reference word, matching assignment or observed recurrence is supplied. For the exact implication, a complete reference interval is unnecessary: the matched host marks may be selected from the full train. For a numerical certificate against the full train, completeness of the relevant finite host catalogue must be established separately.

Our genericity convention is strong in its order of quantifiers. First fix $M$. There is one conull set of its port pairs, with respect to product Riemannian area, before the guest, guest ports, clocks, assignments, gate start and diameter bound are chosen. The guest may have exceptional ports and may depend on the observed reference data. We also discard the null diagonal of coincident host ports, so authentic host times are positive. The conull set is constructed from countably many host identities and analytic incidence problems; see Appendices~\ref{app:genericity} and~\ref{app:curve}. Section~\ref{sec:verification} specifies the chart-law version used by the formal source.

\begin{theorem}[Quadratic-clock synchronization]\label{thm:main}
For every fixed $M$, almost every pair of its ports has the following property. Let $N$ be any closed hyperbolic surface, let $D\ge\diam N$, and let $P,Q$ be eligible polynomial clocks of degree at most two. If \eqref{eq:containment} holds for some $t\ge0$ and
\begin{equation}\label{eq:quadraticwidth}
 W=\begin{cases}
 26D,&N\text{ orientable},\\
 50D,&N\text{ unrestricted},
 \end{cases}
\end{equation}
then $P=Q$ on $[0,\infty)$. The reference surface may have either orientation type.
\end{theorem}

Thirteen refers to the number of hidden witness marks, not to thirteen arbitrary observations or thirteen adjacent entries in the sorted record. The sufficient widths in \eqref{eq:quadraticwidth} are physical guest lengths. In particular, for a recorder band $J$, the premise requires $Q(\B)\cap J\subseteq P(\A)$ and a preimage $Q^{-1}(J)$ containing a physical interval of the stated width. This condition must hold in every admitted competitor. Without a derivative bound or this direct preimage condition, the widths cannot be read as uncalibrated recorder seconds. No complete reference gate or equal guest topology is assumed in Theorem~\ref{thm:main}.

An adaptive differential argument uses thirteen marks to force a rational affine comparison. Four partly overlapping quartets within twelve marks filter denominators and offsets. Five or seven settle the integer rate. Table~\ref{tab:tasks} compares these sufficient, not necessarily optimal, acquisitions.

More generally, let an irreducible defining polynomial for the actual comparison graph $Q^{-1}\circ P$ have a fixed allowed monomial support of size at most $b+1$. Normalize one nonzero coefficient. Thus $b$ bounds coefficient slots; it is not merely the dimension of a parametrized clock family. Put
\begin{equation}\label{eq:Ncomplexity}
 N_b=\max\{12,5+2b\},\qquad
 W_N=2D+(N-1)S,
\end{equation}
where $S=2D$ for an orientable guest and $S=4D$ otherwise. Then $W_{N_b}$ suffices. For polynomial clocks of degrees at most $m,n$, the separated equation $P(X)-Q(Y)$ permits $b=m+n$; its possible reducibility is handled in Appendix~\ref{app:curve}. Affine clocks therefore require twelve windings, with widths $24D$ and $46D$.

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.28\textwidth}c c c X@{}}
\toprule
Task & Witness & \shortstack{Orientable\\guest} & \shortstack{Unrestricted\\guest} & Additional scope\\
\midrule
Necessary affine candidate list & 6 & $12D$ & $22D$ & Finite on compact parameter regions\\
Exact affine synchronization & 12 & $24D$ & $46D$ & Analytic rational reduction and filters\\
Exact quadratic synchronization & 13 & $26D$ & $50D$ & Analytic result, either host orientation\\
Calibrated pointed cover & \shortstack{translated\\word patch} & $344D$ & $344D$ & Or the specified prefix $[0,171D]$\\
\bottomrule
\end{tabularx}
\caption{Different conclusions require different physical acquisitions. Here $D$ bounds the guest diameter. The integer-only orientation table is given separately in Table~\ref{tab:foldwidth}. A witness may be hidden among arbitrarily many other arrivals. The constants are sufficient and are not asserted optimal.}\label{tab:tasks}
\end{table*}

\section{A short translation supplies the witness}\label{sec:windings}
\begin{lemma}[Acquisition of consecutive windings]\label{lem:acquisition}
For every guest with $\diam N\le D$, every $t\ge0$ and every positive integer $N_0$, the interval $[t,t+W_{N_0}]$ contains $N_0$ strictly increasing arrivals
\[
 b_i=d(u',h^i wv'),\qquad 0\le i<N_0,
\]
of one orientation-preserving nonidentity translation $h$, where $W_{N_0}$ is as in \eqref{eq:Ncomplexity}. Their hyperbolic cosines satisfy
\begin{equation}\label{eq:three_modes}
 c_i:=\cosh b_i=\alpha R^i+\beta R^{-i}+H,
 \qquad \alpha,\beta>0,\quad R>1,
\end{equation}
and hence
\begin{equation}\label{eq:recurrence}
 c_{i+3}-c_i=\tau(c_{i+2}-c_{i+1}),\qquad
 \tau=1+R+R^{-1}>3.
\end{equation}
\end{lemma}
\begin{proof}
Each port orbit is a $D$-net in the universal cover. A Dirichlet cell centered at $u'$ lies in the closed $D$-ball, so its side neighbors generate the deck group and some nonidentity neighbor moves $u'$ by at most $2D$. Use that element if it preserves orientation and square it otherwise. The resulting orientation-preserving hyperbolic translation moves $u'$ by at most $S$.

Choose a point at distance $t+D$ on a ray from $u'$. A second-port lift within $D$ gives a seed $b_0\in[t,t+2D]$. The Lorentz action of the translation scales its two null axis directions by $R$ and $R^{-1}$ and fixes the transverse direction. The inner products of future timelike port vectors with the two future null directions give $\alpha,\beta>0$. Since $c_1+c_{-1}>2c_0$, at least one orientation gives $c_1>c_0$. In that orientation the successive differences strictly increase. For the quantitative gap in Section~\ref{sec:spacing}, use the direction with nonnegative initial signed separation of the projected ports along the axis. Taking the inverse if needed changes neither the seed nor the displacement bound, and this direction also gives strict forward increase. The triangle inequality gives $b_i\le b_0+iS$. Eliminating the three modes gives \eqref{eq:recurrence}.
\end{proof}

The acquisition uses the displacement of $u'$ under $h$, rather than merely its translation length. Exceptional guest ports do not prevent the construction. The chosen marks need not be consecutive in the full arrival set.

For a sequence $f$, define
\begin{equation}\label{eq:OM}
 O_i(f)=f_{i+3}-f_i,\qquad M_i(f)=f_{i+2}-f_{i+1}.
\end{equation}
A winding chain obeys $O_i(c)=\tau M_i(c)$ with the same unknown $\tau$ at every start. Moreover, all its hyperbolic cosines lie in $\Q(\alpha,\beta,R,H)$, of transcendence degree at most four. This is a statement about $\cosh b_i$, not about the distances $b_i$ themselves.

\section{The obstruction to integer dilations}\label{sec:integer}
\begin{theorem}[All-trace integer obstruction]\label{thm:integer}
For almost every reference port pair, simultaneously for every integer $j\ge2$, no strictly increasing $K$-tuple $a_0,\ldots,a_{K-1}$ from $\A$ has
\begin{equation}\label{eq:foldrecurrence}
 O_i(\cosh(ja))=\tau M_i(\cosh(ja))
 \quad(0\le i\le K-4)
\end{equation}
for one real $\tau$, where $K=5$ if the host is orientable and $K=7$ otherwise.
\end{theorem}
The quantifier over $\tau$ includes values not realized by a guest. This stronger algebraic conclusion is what later makes finite-error rejection possible.

\subsection{Generic evaluation and the boundary limit}
Use the positive symmetric-matrix model
\[
 \Hh^2=\{U=U^{\mathsf T}>0:\det U=1\}.
\]
Choose a representative $G$ of each host projective deck element with $\abs{\det G}=1$. For an orientation-preserving element the normalized determinant is $+1$. Its action is $V\mapsto GVG^{\mathsf T}$ and
\begin{equation}\label{eq:matrixcosh}
 C_G(U,V)=\tfrac12\tr(\operatorname{adj}(U)GVG^{\mathsf T})
\end{equation}
is the hyperbolic cosine of the displacement. All entries of these countably many matrices generate a countable coefficient field.

For a fixed integer and tuple of host labels, eliminate $\tau$ from \eqref{eq:foldrecurrence} by cross-multiplying the outer and middle differences. The resulting polynomial restrictions have only host coefficients. Excluding their nonidentical zero sets makes every such equality an identity on the product of the two hyperboloid sheets. This exclusion is simultaneous in the integer, the host labels and the unknown trace. In particular, an adaptively chosen guest trace is never added to the genericity field.

Put $\ell_G(x,y)=\det[x,Gy]$ for real two-vectors $x,y$. At rank-one boundary matrices $xx^{\mathsf T},yy^{\mathsf T}$, \eqref{eq:matrixcosh} equals $\ell_G(x,y)^2/2$. Complete $x,y$ to determinant-one frames and use the curves
\[
 U_t=t\,xx^{\mathsf T}+t^{-1}x'x'^{\mathsf T},
 \quad
 V_t=t\,yy^{\mathsf T}+t^{-1}y'y'^{\mathsf T}.
\]
Since $T_j(\cosh a)=\cosh(ja)$ and $T_j$ has leading coefficient $2^{j-1}$,
\[
 t^{-2j}T_j(C_G(U_t,V_t))\longrightarrow \ell_G(x,y)^{2j}/2.
\]
Taking leading terms of the cross-product identities and then complexifying gives a common rational function
\begin{equation}\label{eq:boundaryratio}
 R_*=\frac{\ell_{G_{i+3}}^{\,2j}-\ell_{G_i}^{\,2j}}
 {\ell_{G_{i+2}}^{\,2j}-\ell_{G_{i+1}}^{\,2j}},
 \qquad 0\le i\le K-4.
\end{equation}
No numerical ratio at a vanishing denominator is taken. The middle differences are nonzero polynomials because the assigned deck labels are projectively distinct.

The function $R_*$ is nonconstant. Indeed choose $y$ avoiding the finitely many relative eigenlines for four consecutive labels. The four binary linear forms $\ell_{G_i}(\,\cdot\,,y)$ have distinct projective directions. Their $2j$th powers are linearly independent for $2j\ge4$, by the classical Vandermonde argument; Reznick~\cite{reznick2013} gives the applicable binary-power statement. A constant ratio would contradict that independence. This step deliberately fails at the true rate $j=1$.

\subsection{One denominator and a split matrix pencil}
The common ratio is homogeneous of degree zero separately in $x$ and $y$. If its reduced denominator were constant, the ratio would be a polynomial of bidegree $(0,0)$ and hence constant. Choose one irreducible factor of the reduced denominator. By coprimality with the reduced numerator, this same factor divides every middle difference.

Each difference factors over $\C$ into forms
\[
 \ell_{G-\zeta H},\qquad \zeta^{2j}=1.
\]
These bilinear forms are irreducible: $G-\zeta H$ is nonsingular, since a nonidentity normalized relative deck element is hyperbolic or a glide reflection whose square is hyperbolic, and has no eigenvalue of modulus one. A nonsingular binary bilinear form cannot split into a form in $x$ times a form in $y$. Consequently the common divisor is proportional to $\ell_L$ for one nonzero complex matrix $L$, and
\begin{equation}\label{eq:commonpole}
 G_{i+1}-\zeta_iG_i=s_i L
\end{equation}
for the adjacent middle labels, where $\abs{\zeta_i}=1$ and $s_i\ne0$.

For $K=7$, five middle matrices lie in the same complex plane
\[
 \spanop_{\C}(G_1,L)=\spanop_{\C}(G_1,G_2),
\]
the complexification of a real matrix pencil. A nonzero complex linear functional $\varphi$ with kernel $\C L$ takes the same positive modulus $c$ on all five labels. Their images modulo $\C L$ are nonzero; this follows already from the independence of $G_1,G_2$.

The real matrix $G_1^{-1}G_2$ has distinct real eigenlines. In their basis a normalized projective element of the real pencil has a unique representative of the form $G_1\operatorname{diag}(r,\delta/r)$, with $r>0$ and $\delta\in\{1,-1\}$, after a possible sign change. Write $a=\varphi(G_1\operatorname{diag}(1,0))$ and $b=\varphi(G_1\operatorname{diag}(0,1))$ in the chosen eigenbasis. The level condition becomes
\begin{equation}\label{eq:levelquadratic}
 |a|^2z^2+
 \bigl(2\delta\operatorname{Re}(a\overline b)-c^2\bigr)z+
 |b|^2=0,\qquad z=r^2>0.
\end{equation}
If either $a$ or $b$ is nonzero, an outer coefficient is nonzero; if both vanish the middle coefficient is $-c^2\ne0$. Thus there are at most two projective labels per determinant sign, and at most four in total. Five are impossible. If the host is orientable, only one determinant sign occurs: the two overlapping quartets of a five-mark tuple would force three labels on a level with at most two. This proves Theorem~\ref{thm:integer}.

The proof concerns a common denominator before restriction to a pencil. Finding unrelated poles in different ratios, or restricting to a guessed cyclic subgroup, would not establish \eqref{eq:commonpole}. Absolute-determinant normalization is also essential.

\begin{corollary}[Complete-gate rejection]\label{cor:integergate}
For a good reference pair and an integer $j\ge2$, the inclusion
\[
 \B\cap[t,t+W]\subseteq j\A
\]
is impossible for the widths in Table~\ref{tab:foldwidth}.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:acquisition} supplies the five or seven increasing windings forbidden by Theorem~\ref{thm:integer}.
\end{proof}
\begin{table}[t]
\centering\small
\begin{tabular}{cccr}
\toprule
Host & Guest & Marks & Width\\
\midrule
Orientable & Orientable & 5 & $10D$\\
Orientable & Unrestricted & 5 & $18D$\\
Unrestricted & Orientable & 7 & $14D$\\
Unrestricted & Unrestricted & 7 & $26D$\\
\bottomrule
\end{tabular}
\caption{Zero-offset integer dilation $b=ja$, $j\ge2$. The diameter bound is on the guest. These are the finite-gate conclusions corresponding to the supplied formal endpoint; they do not identify a general clock.}\label{tab:foldwidth}
\end{table}

\section{From an algebraic clock to the identity}\label{sec:synchronization}
The integer theorem requires no differential transcendence. General clocks require two further host properties, proved in Appendices~\ref{app:genericity} and~\ref{app:curve}.

First, if $N$ distinct good host times $a_i$ are matched to $b_i$ whose hyperbolic cosines lie in a field of transcendence degree at most $L$, a polynomial relation with at most $b+1$ monomials forces a rational-slope line through a match whenever
\begin{equation}\label{eq:Axcount}
 N>L+2b.
\end{equation}
The analytic section must pass through the actual adaptive competitor. Ax's theorem is applied to germs, not to a conjecture about particular numerical logarithms. For the actual Nash comparison graph, or for the separated polynomial-clock relation, this gives
\begin{equation}\label{eq:affinereduction}
 b_i=\lambda a_i+h,\qquad \lambda\in\Q_{>0},\quad h\in\R
\end{equation}
at every match, and the corresponding clock identity.

Second, on a private-divisor slice of the host, the exponentials of distinct lengths have independent Kummer characters. For $\lambda=m/q$ in lowest terms, $q>1$, there are independent field automorphisms rotating
\[
 U_k=e^{\lambda a_k},\qquad V_k=U_k^{-1}
\]
as $U_k\mapsto\zeta U_k$, $V_k\mapsto\zeta^{-1}V_k$, while fixing other cells, for a primitive $q$th root $\zeta$. The construction handles the prime two by private half-angle divisors; an odd-prime valuation calculation alone is insufficient.

\subsection{Four overlapping quartets reject proper denominators}\label{sec:denominators}
Use the first twelve matches in winding order, and take starts
\[
 \mathcal I=\{0,2,6,8\}.
\]
For each row there is a private outer index and a private middle index, absent from every other selected row:
\begin{equation}\label{eq:privateindices}
\begin{array}{c|rrrr}
i&0&2&6&8\\ \hline
o_i&0&5&6&11\\
m_i&1&4&7&10 .
\end{array}
\end{equation}
Let $O(f),M(f)$ denote the corresponding four-vectors. Consider
\[
 \mathcal D=[\,O(U)\ \ O(V)\ \ M(U)\ \ M(V)\,].
\]
Its determinant is nonzero. If it vanished, apply $\sigma+\sigma^{-1}-2$ successively at $o_0,o_2,m_6,m_8$. Each operation varies only one row, and multiplies both selected $U,V$ entries by the same nonzero number $\zeta+\zeta^{-1}-2$. Multilinearity leaves, up to sign and these factors,
\begin{equation}\label{eq:reciprocalpivots}
 \left(\frac{U_{o_0}}{U_{o_2}}-\frac{U_{o_2}}{U_{o_0}}\right)
 \left(\frac{U_{m_6}}{U_{m_8}}-\frac{U_{m_8}}{U_{m_6}}\right),
\end{equation}
These are the two-by-two determinants of the chosen private reciprocal pairs. Each is nonzero because the positive $U_k$ are distinct at distinct physical times. This also works for $q=2$, when $\zeta=-1$.

But \eqref{eq:affinereduction} and the winding recurrence would give the nonzero kernel vector
\[
 (e^h,e^{-h},-\tau e^h,-\tau e^{-h})^{\mathsf T}
\]
for $\mathcal D$. Thus a proper rational denominator is impossible. The automorphisms were never applied to the unknown $h$ or $\tau$.

\subsection{The same rows reject a nonzero shift}\label{sec:offset}
It remains to take $\lambda=j\in\N$, $j\ge1$. Put $C_k=\cosh(ja_k)$ and $J_k=\sinh(ja_k)$. The $C_k$ lie in the host cosh field by the Chebyshev identity, whereas
\[
 J_k=U_{j-1}(\cosh a_k)\sinh a_k
\]
has the independent sign of the $k$th radical; the second-kind Chebyshev factor is nonzero for $a_k>0$.

Let $r=\rank[O(C)\ M(C)]$. The increasing positive host times give $O(C)\ne0$, so $1\le r\le2$. Select an $r$-minor realizing that rank. From two other rows choose a private outer index in the first and a private middle index in the second. Adjoin the columns $O(J),M(J)$ and these rows. Applying the two sign differences $\sigma-1$ to the resulting $(r+2)$-minor gives, up to sign, four times the nonzero base minor times the two nonzero selected $J$ entries. The larger minor is therefore nonzero. This proves that $O(J),M(J)$ are independent modulo the entire cosh-column span, whether its rank is one or two.

The proposed recurrence reads
\[
 \cosh h\,[O(C)-\tau M(C)]
 +\sinh h\,[O(J)-\tau M(J)]=0.
\]
Consequently $\sinh h=0$, so $h=0$. The first five or seven windings now invoke Theorem~\ref{thm:integer}, leaving $j=1$.

\subsection{Proof of the main theorem}\label{sec:main-proof}
For a chain of $N_b$ windings, \eqref{eq:three_modes} gives $L\le4$, and $N_b>4+2b$ gives \eqref{eq:affinereduction}. Twelve of those marks suffice for the two filters, after which the integer theorem forces the identity comparison. The clock identity holds on the comparison ray and then on the whole physical half-line by analyticity and continuity.

For two degree-two clocks, $b\le4$ and $N_b=13$. Lemma~\ref{lem:acquisition} gives $2D+12(2D)=26D$ for an orientable guest and $2D+12(4D)=50D$ otherwise. For affine clocks $b\le2$, the twelve-mark filter sets the sufficient widths at $24D$ and $46D$. This completes the proof of Theorem~\ref{thm:main}.

The repeated entries in overlapping quartets are accounted for by \eqref{eq:privateindices}. Four consecutive starts would not have the same privacy property. Nor is this proof a count of unknown clock coefficients: the field-containment step, the adaptive analytic reduction and the two arithmetic filters perform different tasks.

\section{Six windings give finite affine alternatives}\label{sec:affine}
There is a smaller test that avoids Ax's theorem and the Kummer argument. Suppose physical guest lengths are compared with host lengths by
\[
 b=sa+h,\qquad s>0,\quad h\in\R.
\]
Only rational linear independence of distinct host times is needed; a direct geometric proof is given in Appendix~\ref{app:affine}.

\begin{proposition}[Necessary affine list]\label{prop:affine}
Fix a good host, a diameter bound $D$ on the guest, and a gate $[t,t+W_6]$ with $t\ge0$. The affine parameters $(s,h)$, $s>0$, of complete guest fits lie in a locally finite set. For a finite catalogue of those authentic host times the necessary candidate list is finite. Each increasing host sextuple contributes at most $339$ positive rate candidates and at most two offsets per rate.
\end{proposition}
Unlike exact affine synchronization in Section~\ref{sec:synchronization}, this shorter-gate test only supplies necessary alternatives. Surviving roots need not be physical; there need not be a single global finite list for the full train.

For six increasing host marks let $x_i=e^{sa_i}$ and $w=e^{2h}$. Up to a common factor the proposed guest hyperbolic cosines are $wx_i+x_i^{-1}$. Form the three-by-four matrix, with rows $i=0,1,2$,
\[
 B_i=(O_i(x),O_i(x^{-1}),M_i(x),M_i(x^{-1})).
\]
The recurrence would give the kernel vector $(w,1,-\tau w,-\tau)$, whose coordinates satisfy $v_0v_3-v_1v_2=0$. Let $D_k$ be the determinant after deleting column $k$, without adding a cofactor sign. A division-free necessary condition is
\begin{equation}\label{eq:eliminant}
 F(x):=D_0D_3-D_1D_2=0.
\end{equation}
It holds both when the matrix has rank three and when all maximal minors vanish.

The fixed Laurent polynomial $F$ has $680$ nonzero terms. Its nonvanishing is witnessed exactly by
\[
 F(2,3,5,7,11,13)=\frac{75436096}{2630252625}.
\]
Rationally independent $a_i$ make its monomial exponents distinct after substitution $x_i=e^{sa_i}$. A sum of $680$ distinct real exponentials has at most $679$ real zeros, counting multiplicity, by induction and Rolle's theorem. Inversion exchanges both column pairs and gives $F(e^{-sa})=-F(e^{sa})$. Zero is a root; hence at most $339$ roots are positive.

For each positive root, comparing the first two recurrence rows gives a nonzero polynomial of degree at most two in $w$. Its nonvanishing, including the possible low-rank case, is established in Appendix~\ref{app:affine}. Since $w>0$ determines $h$ uniquely, at most two offsets remain. The third row, trace sign, gate and geometric conditions can only remove candidates.

On any compact parameter set with $s$ bounded away from zero and $h$ bounded, only finitely many host marks can match a bounded physical gate. Enumerating their sextuples proves local finiteness. This conclusion supplies a necessary finite search, not efficient exact root isolation or an equality decision from unrestricted real-number oracles.

\section{Finite-error rejection from anonymous data}\label{sec:certificates}
Exact identifiability does not by itself give a usable error allowance. We first obtain separation of the true hidden chain, then use a compact recurrence search. Finite exponential recurrences and annihilating filters are classical tools in sampling and Prony-type reconstruction~\cite{vetterli2002,peter2011}; here the recurrence is a necessary test over anonymous assignments, not a uniformly sampled signal model.

Guest completeness concerns every true arrival in the physical interval, before perturbation. Acquisition by noisy recorder timestamps must include endpoint collars sufficient for the stated clock and error bounds, unless physical completeness is certified directly. Clipping an uncollared noisy recording band does not establish this premise.

\subsection{A diameter prior separates the selected windings}\label{sec:spacing}
Write the winding distances in signed Fermi coordinates about a translation of length $\ell$:
\begin{equation}\label{eq:fermi}
 \begin{aligned}
 c_i&=A_0\cosh(v+i\ell)+H,\\
 A_0&=\cosh r\cosh s,\quad H=-\sinh r\sinh s.
 \end{aligned}
\end{equation}
Choose the translation direction so $v\ge0$. Since $\abs H\le A_0$, for $x=v+i\ell\ge0$,
\[
 c_i\le2A_0\cosh x,\quad
 c_{i+1}-c_i\ge A_0\cosh x(\cosh\ell-1).
\]
Thus $c_{i+1}/c_i\ge\cosh^2(\ell/2)$. The function $\log\cosh$ is $1$-Lipschitz on the nonnegative axis, giving
\[
 b_{i+1}-b_i\ge2\log\cosh(\ell/2).
\]

Every point is within $D$ of the projected closed geodesic. A shortest segment to a nearest point on that geodesic is normal to the chosen local branch. The normal exponential tube therefore covers the quotient even if its parametrization overlaps. Its image area is at most the parametrized area $2\ell\sinh D$. Gauss--Bonnet therefore gives
\begin{equation}\label{eq:spacing}
\begin{aligned}
 \sigma_D&=\begin{cases}
 2\pi/\sinh D,&N\text{ orientable},\\
 \pi/\sinh D,&N\text{ unrestricted},
 \end{cases}\\
 \ell&\ge\sigma_D,\qquad
 g_D:=2\log\cosh(\sigma_D/2)>0.
\end{aligned}
\end{equation}
This is the standard tube-area mechanism behind diameter--systole bounds; Katz~\cite[proof of Theorem~2.1, equation~(2.1)]{katz2019} applies it to a systolic geodesic; here it applies directly to the chosen orientation-preserving translation, even if it is not primitive. The same tube calculation with the nonorientable area lower bound yields the second line here.

The selected gaps belong to $[g_D,S]$. Therefore at error $\varepsilon$ with $2\varepsilon<g_D$, matches to the selected marks use distinct, ordered host centers even if the general matching rule allows reuse. Omitting this separation would leave a constant repeated target as a false zero-residual recurrence.

\subsection{A certificate for every wrong integer}\label{sec:integer-error}
Fix the integer-only gate $I=[t,T]$ from Table~\ref{tab:foldwidth}. For some trial collar $\varepsilon_0>0$, acquire every host mark through $(T+\varepsilon_0)/2$. A certified positive lower bound $a_{\min}$ on nonzero catalogue times gives the finite cutoff
\[
 2\le j\le (T+\varepsilon_0)/a_{\min}.
\]
Use a total physical trial error satisfying $0<\varepsilon\le\varepsilon_0$ and $2\varepsilon<g_D$. Then any positive matched center obeys $ja\le T+\varepsilon_0$, which justifies both the acquired prefix and the cutoff. Authentic good-host catalogues have no zero time. If a contaminated catalogue contains zero, retain tuples mixing it with positive centers at the tested integers; beyond the cutoff zero alone cannot supply a separated chain. The collar and cutoff require actual completeness information, not a numerical guess about unseen arrivals.

For an eligible increasing $K$-tuple put $x_i=ja_i$, $z_i=\cosh x_i$ and $E=e^\varepsilon$. Every possible true ordinate lies in
\begin{equation}\label{eq:ordinateinterval}
 y_i=\cosh b_i\in[z_i/E,Ez_i].
\end{equation}
For each quartet form interval outer and middle differences $O\in[O_-,O_+]$, $M\in[M_-,M_+]$. One common trace must satisfy
\begin{equation}\label{eq:traceinterval}
\begin{gathered}
 3\le\tau\le1+2\cosh S,\\
 O_-\le\tau M_+,\qquad \tau M_-\le O_+ .
\end{gathered}
\end{equation}
For a fixed nonnegative trace, these inequalities hold exactly when $[O_-,O_+]$ intersects $[\tau M_-,\tau M_+]$: they test one quartet with independently relaxed differences, not an actual shared-ordinate fit. No division by a middle interval containing zero is needed. Intersect them for all consecutive quartets and reject the tuple if the intersection is empty. Rejecting every tuple at every eligible integer certifies that no complete guest gate can fit at that total physical error.

This test relaxes the shared ordinate constraints, so a surviving tuple is merely inconclusive. At zero error a survivor would be an actual recurrence with one real trace, forbidden by Theorem~\ref{thm:integer}. There are finitely many tuples and integers, and the trace interval is compact. A sequence of feasible tests with errors tending to zero would therefore have a forbidden limiting tuple. Hence a positive passing tolerance exists for authentic data at a good host pair.

For computable catalogues with sound outward enclosures, dovetailing finer enclosures and decreasing positive trial errors eventually certifies such a tolerance. This does not enumerate a spectrum from an unspecified geometric presentation. Additional spurious host marks may defeat the generic existence guarantee; if the enlarged catalogue nevertheless passes, the rejection is still sound.

If host timing error is $h_A$, guest error $h_B$ and the discrepancy between the noisy readings is $d$, the physical budget against $j\A$ is
\begin{equation}\label{eq:errorbudget}
 h_B+d+jh_A.
\end{equation}
The all-integer statement above fixes one total physical error $\varepsilon$, independent of $j$. Equation~\eqref{eq:errorbudget} is a per-fold conversion of instrumental errors: a certificate at radius $\varepsilon$ excludes a fold only when its full converted budget, including any certified drift or offset, is at most that radius. A fixed positive host error $h_A$ does not by itself give the same all-integer guarantee, because $jh_A$ grows with $j$.

For an uncertain catalogue, an all-integer instrumental-error claim also requires a cutoff valid for its full target intervals and a certified positive lower bound on nonzero admissible target times. The cutoff above cannot simply be retained when the error exceeds its fixed collar. Without that additional cutoff, the conclusion covers only the folds whose budgets and collars have been checked. The allowance is neither uniform in the gate start nor independent of the host pair.

\subsection{A prescribed compact family of wrong clocks}\label{sec:compact-error}
There is a broader, still one-sided rejection result for remote clock families. Fix a sufficient gate $I$ for $N=N_b$, a reference clock $P$, and a compact parameter set $\Theta$ of eligible clocks $Q_\theta$ with a uniform comparison-complexity bound. Assume joint continuity on $\Theta\times I$ and $Q_\theta\ne P$ for every $\theta$.

Let $Z$ be a finite complete reference recorded catalogue covering every $Q_\theta(I)$ with a positive recorder-coordinate collar. Search all $\theta$, all $b_i\in I$, all $z_i\in Z$, and all $\tau\in[3,1+2\cosh S]$ subject to
\begin{equation}\label{eq:compactsearch}
\begin{gathered}
 b_{i+1}-b_i\ge g_D,\qquad
 O_i(\cosh b)=\tau M_i(\cosh b),\\
 \mathcal R=\max_i|Q_\theta(b_i)-z_i|.
\end{gathered}
\end{equation}
Repetitions in the proposed $z_i$ may be allowed. The search does not require these variables to arise from an actual guest.

\begin{proposition}[Positive margin on a remote compact family]\label{prop:compact}
For authentic data of a good host pair, the infimum of $\mathcal R$ in \eqref{eq:compactsearch} is positive, with value $+\infty$ if the feasible set is empty. Under effective compactness and computable interval evaluation, a positive lower bound can be certified by finite interval coverings.
\end{proposition}
\begin{proof}
The search set is compact. At zero residual, increasing $b_i$ and clocks force distinct increasing $z_i=P(a_i)$. Any sequence satisfying the recurrence has all its hyperbolic cosines in $\Q(c_0,c_1,c_2,\tau)$, of transcendence degree at most four. Thus the proof of Section~\ref{sec:synchronization} applies to these recurrence variables directly: the filters need only the recurrence, and the final integer step is the all-trace theorem. It forces $Q_\theta=P$, a contradiction. Compactness gives a positive minimum.

For the effective statement, use effective finite covers of $\Theta$ with a certified evaluation modulus, or closed coefficient boxes with interval evaluation. Cover the remaining compact variables and enumerate the finite catalogue assignments. Convergent outward bounds on the recurrence, spacing and residual eventually exclude every box at a sufficiently small positive trial error. This certifies a lower bound; it is not an exact optimization oracle.
\end{proof}
The family must exclude the true clock. Arbitrary added host marks preserve the soundness of a successful certificate but not the positivity guarantee. Observation errors and all boundary collars must be included in recorder units once. This result gives neither coefficient resolution near $P$ nor a uniform modulus over all clocks.

\subsection{Two exact-arithmetic examples}\label{sec:examples}
The supplied controls use a closed orientable arithmetic quotient associated with $-3x_0^2+x_1^2+x_2^2$, at congruence level $53$, and two specified rational hyperboloid ports. Exhaustive row-and-column enumeration gives $31$ valid orbit first columns but $28$ distinct true coshes in the relevant prefix. Eight extra arrivals give $36$ anonymous targets. Appendix~\ref{app:benchmark} records the geometry and the completeness bound.

For orientable guests with diameter at most $D=\log12$, a five-mark scan rejects every real zero-offset dilation $s\ge2$ for the guest gate $[0,10\log12]$ at total physical error
\[
 \varepsilon=\log(101/100)\simeq0.00995033.
\]
Directed interval arithmetic covers $[2,6]$ by $190$ closed subintervals, using $379$ tree nodes; only four targets remain eligible at $s=6$, and that count cannot increase thereafter. This is an interval certificate for the whole half-line, not a grid of rate tests.

A second calculation, with the same orientable-guest diameter prior and reference clock $P(a)=a$, adds $16$ further distinct false arrivals, giving $52$ targets, and uses the longer gate $[0,26\log12]$. At recorder error $10^{-4}$ it rejects the entire quadratic family
\begin{equation}\label{eq:quadraticbox}
\begin{gathered}
 Q(b)=pb+qb^2,\\
 \frac17\le p\le\frac{18}{125},\qquad
 \frac1{2000}\le q\le\frac1{1900}.
\end{gathered}
\end{equation}
On the full parameter rectangle, $233$ thirteen-tuples pass safe seed/step pruning and four survive the loose common-trace test. Bisecting both coefficients yields four closed rectangles with no survivors. Both calculations use the orientable guest step bound $S=2D$; the host's orientability alone does not justify that bound. They are not certificates for unrestricted guests at these shorter gates.

The guest prior is nonempty: the Bolza surface has diameter $\arcosh(3+2\sqrt2)<\log12$ by Stepanyants et al.~\cite{stepanyants2025}. The arithmetic host is not asserted to be Bolza, to be generic, or to admit a correct-clock fit in that prior. These successful interval exclusions use acquisition, spacing and necessary recurrence inequalities; their soundness does not require the host ports to be generic or invoke the adaptive Ax or Kummer steps. Those steps enter the general positive-margin proposition, rather than these particular successful certificates. An off-axis positive control plants an admissible recurrence chain at the interior rate $8/3$ despite rejection at rates $2$ and $3$. This demonstrates why endpoint sampling is unsound; it is not a complete compact-quotient construction. The supplied AP2 v0.2 replay records byte-identical reproduction of the outputs of all six retained final-stage controls.

\section{Geometry after calibration, and limits}\label{sec:geometry}
Clock identification and geometric identification use different witnesses. After synchronization, a complete guest prefix $[0,171D]$ or any complete guest interval of width $344D$ contained in the host train forces a finite Riemannian covering $N\to M$ carrying the unordered port pair to the reference pair. This calibrated result is stated and proved in Appendix~\ref{app:cover}. Only the guest diameter is bounded for the one-sided conclusion.

For equality of complete predictions on the corresponding calibrated interval, the two-sided finite-patch result gives isometry when both diameters are at most a common $D$. Before synchronization, a common recorder band must supply the required physical intervals in both admitted models. A known uniform bound $P',Q'\le L$ on the relevant preimages makes a recorder width of at least $L$ times the required physical width sufficient, provided the band lies above the clock starting values.

The cover direction cannot be replaced by isometry under containment alone. Compatible ports on a proper finite cover produce a subset of the base surface's arrival set. Aougab, Lahn, Loving and Miller~\cite[Theorem~3]{aougab2023} compare covers of a common base via simple elevations. Their effective characterization~\cite[Theorem~2]{aougab2026} uses a finite self-intersection cutoff in its lifting test. Our inputs have no given covering maps or marked closed curves; neither cover theorem supplies our bounds.

Several boundaries matter even for exact data.

\paragraph{Genericity is necessary for the recurrence obstruction.}
Put both host ports on the axis of a closed geodesic, at positions $0,t$, and guest ports at $0,2t$ on the same surface. A host translation of length $\ell$ gives host marks $t+k\ell$, while its square gives guest marks $2t+2k\ell$. Thus an exceptional host pair has indefinitely many consecutive doubled matches. These axis marks refute a universal version of Theorem~\ref{thm:integer}. They need not constitute a complete guest interval and therefore do not disprove complete-gate synchronization.

\paragraph{Clock complexity is necessary.}
Take a finite physical band $[a,b]$, and let $S_0$ include its endpoints and every arrival of a fixed surface in that band. For sufficiently small $\eta>0$,
\[
 Q(t)=t+\eta\prod_{s\in S_0}(t-s)^2
\]
is proper, has positive derivative on the physical half-line and agrees with the identity on $S_0$. The derivative of the perturbing polynomial is bounded below, so such an $\eta$ exists. Monotonicity and the fixed endpoints prevent additional marks entering the recorder band. Unrestricted polynomial degree therefore defeats finite clock identification.

\paragraph{A complete gate is stronger than an arbitrary thinning.}
The proof uses consecutive powers of one guest translation. Sparse harmonic coincidences can omit that witness. The retained lineage contains infinite wrong-fold overlaps under different sampling conditions, so neither finite intersection at every wrong rate nor recovery from an arbitrary sparse record is claimed.

\paragraph{Physical scale and numerical conditioning remain external.}
Fixing curvature at $-1$ fixes a length scale; an unknown curvature or propagation-speed scale is not separately identified here. Late windows can contain very close arrivals. The results do not supply a bandwidth requirement, a uniform timing tolerance, a minimal width, or a practical global decoder. Local stability of parameters requires isolated reference marks, collars and a suitable local chart; the compact clock certificates above answer the narrower question of rejecting a prescribed remote family.

\paragraph{Dimension two is used essentially.}
A hyperbolic translation in higher dimension may rotate its normal space, adding modes to \eqref{eq:three_modes}. The one-sided surface theorem is not extended to those geometries. Higher-dimensional and density results, the ideal heat/wave interpretations, and the separately verified flat-torus branch are preserved in the deferred-findings note.

\section{Formal evidence and analytic scope}\label{sec:verification}

The supplied Lean evidence concerns selected statements and does not certify
the complete clock-identification argument. The most direct geometric
endpoint is \texttt{C179FoldReview.ae\_no\_complete\_gate}, a faithful port
of \texttt{A62U5.Deck.ae\_no\_complete\_gate}. Its hypotheses are a fixed
torsion-free, properly discontinuous subgroup of
$\operatorname{PGL}(2,\mathbb R)$ with compact upper-half-plane orbit
quotient, and a $\sigma$-finite law absolutely continuous with respect to Lebesgue
measure on the two-port lift chart. For almost every quotient-port pair under
the pushed-forward law, the theorem excludes complete zero-offset integer
folds for every choice of both host lifts and every eligible adaptive compact
guest and its lifts, nonnegative start and diameter bound, and integer factor $j\ge2$. The guest gate is a closed physical interval. Its four sufficient widths are $10D,18D,14D,26D$ according to the host and
guest orientation branches specified above.

This endpoint includes the passage from the actual compact quotient
presentation to normalized representatives, the spectral separation of
distinct deck labels, the lift-independent generic-port statement, and
acquisition of the required five- or seven-mark guest chain. The same acquisition result with its parameter $L=10$ supplies a thirteen-mark witness, not a proof of Theorem~\ref{thm:main}. The diameter is
taken in the explicitly descended orbit distance. The companion
\texttt{A62U5.Deck.ae\_surface\_area\_patch} admits chart laws with the
specified hyperbolic product-area density $1/(y_1y_2)^2$. Identifying these
objects with an independently constructed smooth manifold and its
Riemannian volume remains an analytic interpretation.

Historical formal evidence also verifies an arbitrary-offset rational-rate
obstruction at specified arithmetic interfaces. In
\texttt{A62U5.RoundTwo.prime\_sieve\_no\_guest}, independent prime power
classes, generated radical fields, and a specialization to the physical
exponential values imply the required cosh-matrix nonfactorization. This is
a rectangular arithmetic interface, not the four overlapping rows used in
Section~\ref{sec:synchronization}. A dyadic
specialization derives the square classes from explicit private half-angle
divisors. These statements do not themselves construct the required
interfaces from generic physical host ports.

Accordingly, the adaptive incidence-section and differential-Ax reduction,
the generic physical inputs to the rational-rate argument, and the complete
general-clock conclusions retain analytic proofs. In particular, the
$26D$ quadratic-clock bound for an orientable guest is distinct from the
formally checked $26D$ unrestricted integer-fold bound. The six-mark finite
ambiguity result, the DRE9 finite-error bounds and numerical certificates
likewise receive no new formal-verification claim here. The separate B21
flat-torus packet takes a discrete countable source subgroup of a fixed
finite-dimensional Euclidean space and a Haar-generic observer before
the radius and rival are chosen. With a source $\rho$-net and equality
of complete squared-radius sets through ordinary radius $10\rho$, it
concludes a quotient isometry preserving zero and the observed point. It supplies no step in the hyperbolic clock theorem and is documented
among the deferred findings.

The selected fold review records private detached native-proof and Solution
kernel checks with Lean~4.36.0 and pinned Mathlib, together with comparison
to an independently stated Challenge and standard-axiom audits. The
historical component evidence uses Lean~4.35.0-rc4 and its own Mathlib pin;
its scientific source freeze is through CRITIC2, although the preferred
analytic head is DRE9. Exact commits, endpoints and saved-receipt boundaries
are listed in the supporting scope note. This revision compared the exact
source declarations and source/receipt hashes and performed no new Lean
build. These are scoped internal records, not public Comparator
or venue-acceptance results.

\section*{Research contributions and AI involvement}
Mark Gladden conceived and directed the AbPh research program at EQP AI, designed its prototype orchestration and research controls, selected and supervised the research directions, and oversaw criticism, repair, formalization and manuscript preparation. The program uses structured prompts and semantic catalysts to generate mathematical hypotheses; these are sources of ideas, not mathematical evidence.

OpenAI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, internal criticism, Lean source preparation and writing. This paper is an AI-assisted reconstruction of the retained candidate, with substantive mathematical content generated during that workflow. Its internal AI reviews are not external human peer review. Analytic arguments beyond the stated formal scope remain subject to specialist review. The author is responsible for the manuscript and for decisions about any later submission.

Version 0.2 includes a further model-assisted reading of the primary literature, exact formal statements and retained controls, with the assessment and applied changes supplied separately. No new Lean build or formalization was commissioned for this revision.

\section*{Acknowledgments and availability}
The author thanks the researchers whose results and methods are cited at their point of use, and the contributors to Lean and mathlib. EQP AI supported the work through its research workflow and computing resources. Citation implies neither participation nor endorsement.

This is a private working manuscript. The accompanying package contains editable sources, a source/version index, a claim-to-source map, the unchanged cumulative scientific input, selected supplied proof packets and exact-arithmetic controls. It distinguishes archived records from checks performed during this preparation. Comparison-paper full texts are linked in the source index and are not redistributed.

% Single-column appendices keep the field arguments and matrix formulas readable.
\clearpage
\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Generic host fields, logarithms and radical characters}\label{app:genericity}
This appendix gives the analytic host properties used in Section~\ref{sec:synchronization}. They are stronger than rational independence of the arrival times, and their physical construction is not supplied by the conditional arithmetic interfaces in the Lean packet.

\subsection{A slice with private branch points}\label{app:private-divisors}
Fix a lift of the source port in the upper half-plane. Write its distinct orbit centers as $(z_i,h_i)$, with $h_i>0$, and let the receiver have horizontal coordinate $y$ and variable height $x>0$. For any finite collection of labels, choose $y$ outside the exceptional set where a horizontal separation vanishes or two pairs $(h_i,|y-z_i|)$ coincide. In dimension two these exclusions are finite unions of points for each finite collection; all labels give a countable null union. Put $s_i=|y-z_i|>0$. Then
\begin{equation}\label{eq:slicecosh}
 c_i(x)=\cosh a_i(x)=\frac{x^2+h_i^2+s_i^2}{2xh_i},\qquad
 H_i(x)^2=c_i(x)^2-1.
\end{equation}
The four simple zeros $\pm h_i\pm\mathrm i s_i$ of $c_i^2-1$ are private to the $i$th radical. Therefore the square classes of these radicands are independent. The field
\[
 E=\C(x)(H_1,\ldots,H_N)
\]
has degree $2^N$ over $\C(x)$, with an independent sign change for each $H_i$. Choose the physical branch $H_i>0$ and set $X_i=c_i+H_i=e^{a_i}$.

\subsection{Logarithmic independence is a germ statement}\label{app:log-germs}
Above $x=0$ all sign choices occur independently and are unramified, since
\[
 H_i/c_i=\pm\sqrt{1-c_i^{-2}}
\]
has both power-series expansions there. The valuations of $X_i$ at these points are all vectors in $\{1,-1\}^N$. On the connected multiquadratic covering, join the physical basepoint to a small loop about each point over zero, avoiding poles and zeros, and retrace the joining path after the loop. Each resulting loop fixes elements of $E$ and adds $2\pi\mathrm i$ times the valuation vector to $(a_i)$.

The integer span of these vectors contains twice each coordinate vector. Hence its translates are Zariski dense in $\C^N$. A polynomial relation among the logarithm germs over $E$, continued around all these loops, would vanish on that full grid of translates at every nonsingular basepoint. Every coefficient would therefore vanish. Thus the $a_i$ are algebraically independent as germs over $E$.

The incidence argument of Appendix~\ref{app:curve} uses germ independence only. No independence of specialized logarithm values over a numerical field is needed here. The separate specialization of the algebraic fields used by the clock filters is given below.

\subsection{All rational denominators, including powers of two}\label{app:kummer}
For a fixed finite label list, take the outer port coordinates $u=(v_1,v_2,y)$ in a lift chart. Let $k(u)$ be the algebraic closure in $\C$ of the field generated by a fixed countable deck field and the outer coordinates and selected orbit-center data. It contains the half-angle coefficients on each sign chart. The constants are fixed on this slice; do not adjoin the receiver height or the adaptive offset or trace. For this subsection write $k=k(u)$ and let $K=k(x)$ and $E_0=K(H_1,\ldots,H_N)$. For an odd prime $p$, suppose
\[
 \prod_i X_i^{v_i}=Y^p,\qquad Y\in E_0.
\]
Subtracting two valuations above zero differing only at index $i$ gives $2v_i=0\pmod p$, hence $p\mid v_i$ for every $i$. This argument supplies no such conclusion at the prime two.

For that prime use
\begin{equation}\label{eq:halfangle}
 D_i^\pm=\frac{c_i\pm1}{2}
 =\frac{(x\pm h_i)^2+s_i^2}{4xh_i}.
\end{equation}
Each of the $2N$ functions has a private simple zero, so their square classes over $K$ are independent. Adjoining all their square roots has degree $2^{2N}$, whereas adjoining the $H_i$, with $H_i^2=4D_i^+D_i^-$, has degree $2^N$. Moreover,
\[
 \sqrt{X_i}=\sqrt{D_i^+}+\sqrt{D_i^-},\qquad
 \sqrt{D_i^+}=\frac{\sqrt{X_i}+1/\sqrt{X_i}}{2}
\]
with compatible branches. Thus adjoining the $\sqrt{X_i}$ to $E_0$ gives precisely the remaining degree $2^N$. The $X_i$ are independent modulo squares over the full sign field.

Independence modulo every prime implies independence modulo every integer $q>1$. Indeed, if $\prod_i X_i^{v_i}=Y^q$ and $p\mid q$ is prime, prime-level independence gives $v_i=pw_i$ for every $i$. Then $\prod_i X_i^{w_i}=\zeta Y^{q/p}$ for a $p$th root of unity $\zeta$. Because $k$ contains all roots of unity, choose $\eta\in k$ with $\eta^{q/p}=\zeta$ and apply induction to $\prod_i X_i^{w_i}=(\eta Y)^{q/p}$. Thus $q\mid v_i$ for every $i$. The Kummer correspondence~\cite[Theorem~5.30]{milne2022} now gives
\[
 \operatorname{Gal}\bigl(E_0(X_i^{1/q}:1\le i\le N)/E_0\bigr)
 \cong(\Z/q\Z)^N.
\]
For $m$ coprime to $q$, replacing $X_i^{1/q}$ by $X_i^{m/q}$ permutes the characters. For a height transcendental over $k$, evaluation on the positive physical branches embeds each finite radical field over $k(x)$ into $\C$. A nonzero algebraic function over $k(x)$ cannot specialize to zero or acquire a pole at such a height: its minimal polynomial, or that of its inverse, would give a nonzero polynomial over $k$ vanishing there. Conjugating the function-field automorphisms by this embedding transports the independent rotations to the evaluated field, a subfield of $\C$; these are not automorphisms of the ordered field $\R$. For clarity, the set of excluded heights is measurable in the full chart, not just in each slice. Algebraicity over $k(u)$ is equivalent to algebraicity over the unclosed generated field. A polynomial relation for the height over that field, after clearing nonzero rational-expression denominators, is one of a countable list of equations
\[
 p(u,x)=\sum_{j=0}^m c_j(u)x^j=0 .
\]
Indeed the finitely many outer data enter as analytic functions, or piecewise analytic functions on the sign charts, and polynomial expressions in them over the fixed deck field are countable. In each equation retain only outer inputs where some $c_j(u)$ is nonzero. Its exceptional set is Borel and has finitely many height roots in each slice. Fubini therefore gives a null set in each full port chart. The private-divisor exclusions are also Borel and fiberwise null in the horizontal coordinate. A countable union over all finite label lists, charts and changes of lifts gives one conull set. Transcendental specialization on this set works simultaneously for every finite radical degree $q$ without adding any adaptive guest data to the field.

\section{The adaptive algebraic-curve reduction}\label{app:curve}
\begin{lemma}[Rational line through an actual match]\label{lem:curve}
For almost every port pair on each fixed host, let $a_1,\ldots,a_N$ be distinct host lengths and $b_1,\ldots,b_N$ arbitrary real numbers. Suppose all $\cosh b_i$ belong to a field of transcendence degree at most $L$ over $\Q$, and
\[
 H(a_i,b_i)=0\quad(1\le i\le N),
\]
where $H$ is a nonzero real polynomial on a fixed monomial support of size at most $b+1$. If $N>L+2b$, then $H$ has a real line factor $Y=\lambda X+h$, with $\lambda\in\Q$, passing through one of the actual matched pairs.
\end{lemma}
The field, coefficients and matches may depend on the observed host pair. Horizontal and negative-slope lines are allowed in this general lemma. Positivity of the clock derivatives is used only when it is applied to clocks.

\subsection{An analytic section through the chosen competitor}\label{app:analytic-section}
We construct the exceptional set on the full port chart before selecting the
competing coefficients or matches. Fix a finite deck-label list and a real
analytic lift chart with coordinates $z=(v_1,v_2,y,x)$ for the source and
receiver, excluding coincidences at which a selected distance is zero.
Normalize one nonzero coefficient of $H$ to one. Choose a maximal algebraically independent subset
$g_1,\ldots,g_\ell$ of the finitely many $\cosh b_i$, with $\ell\le L$.
All those values are algebraic over the field generated by this subset. Encode this by rational-coefficient polynomials
$P_i(g,T)$ with
\[
 P_i(g,\cosh b_i)=0,
\]
and retain a chart on which one coefficient of each $P_i(g,T)$ is nonzero.
This last condition prevents a vacuous polynomial relation.

For fixed labels, monomial support, normalized coefficient, generator indices
and polynomial
encodings, these equations, the identities selecting the $g_j$ from $\cosh b_i$
and $H(a_i(z),b_i)=0$ define a local semianalytic incidence set in $(z,\operatorname{coeff}(H),b,g)$. Use a compatible
real analytic stratification for each encoded incidence set, as in
Bierstone--Milman~\cite[Corollary~2.11]{bierstone1988}. Project each stratum
to the four port coordinates $z$. Its critical values form a null set by
Sard's theorem~\cite{sard1942}, including the entire image of a stratum
of dimension below four. The critical locus is relatively closed in its
stratum and admits a countable compact exhaustion, so its image is measurable. There are countably many strata, charts, finite label lists,
supports and rational polynomial encodings, so their exceptional values
still form a null set. The unknown real coefficients, matches and field
generators are variables in these incidence sets, not members of a list
over which an uncountable union is taken.

At a port pair outside this exceptional set, every actual incidence point
lies on a stratum whose projection is a submersion there. The real analytic
submersion theorem therefore gives a local analytic section \emph{through
that point}. Restrict this section to the line that fixes $(v_1,v_2,y)$ and
varies the receiver height $x$. Intersecting with the private-divisor
conditions of Appendix~\ref{app:genericity} leaves a conull set of port pairs.
The resulting one-variable germs retain the actual coefficients and matches
at the chosen pair. Thus no nearby replacement competitor is substituted for
the adaptive competitor being tested. Countable changes of lift charts
preserve the same conclusion on the quotient.

Complexify the section germs. Let $K$ be the field generated over $\C$ by
the normalized coefficient germs. If $k=\trdeg_{\C}K$, then $k\le b$.
The independent host logarithms permit a subcollection of size
\[
 s\ge N-k
\]
that is algebraically independent over $K$. For each selected index,
$H(a_i,Y)$ is a nonzero polynomial and $b_i$ is algebraic over $K(a_i)$.

\subsection{Differential Ax and the two coefficient losses}\label{app:ax}
Suppose first that the $2s$ germs $a_i,b_i$ are rationally linearly independent modulo constants. Apply Ax's ordinary differential theorem~\cite{ax1971} in the field of meromorphic germs, whose derivation $D=d/dx$ has constant field $\C$. The pairs satisfy $D(e^f)/e^f=Df$, so the theorem gives
\[
 \trdeg_{\C}\C(a_i,b_i,e^{a_i},e^{b_i}:i\text{ selected})\ge2s+1.
\]
An accessible restatement of the differential-field theorem is given by Kuhlmann, Matusinski and Shkop~\cite{kuhlmann2013}. The required assertion is a proved differential theorem, not the numerical Schanuel conjecture.

On the other hand, adjoining $K$, the $s$ selected $a_i$, the physical coordinate $x$ and the $L$ generator germs $g_j$ costs at most $k+s+1+L$ transcendence degrees. The $b_i$ are algebraic over the corresponding $K(a_i)$; the $e^{a_i}$ are algebraic over $\C(x)$ by \eqref{eq:slicecosh}; and $e^{b_i}$ is algebraic over its cosine. Thus
\[
 2s+1\le k+s+1+L,\qquad
 N\le s+k\le L+2k\le L+2b,
\]
a contradiction. This accounts for both coefficient losses. Merely comparing a number of times with a number of parameters would not establish the result.

\subsection{A formal partial derivation forces the line}\label{app:forced-line}
There is therefore a nontrivial rational relation
\[
 \sum_i(u_i a_i+v_i b_i)=c,\qquad c\in\C.
\]
Some $v_j$ is nonzero, since the selected $a_i$ are independent over $K$. On $K(a_i:i\text{ selected})$, take the formal partial derivation in $a_j$, fixing $K$ and the other $a_i$, and extend it through the separable algebraic $b_i$. This is a different derivation from the physical $d/dx$ used above. It kills every other $b_i$ and gives
\[
 \partial b_j=-u_j/v_j=\lambda\in\Q.
\]
The element $h=b_j-\lambda a_j$ is therefore algebraic over $K$. To see this directly, differentiate its monic minimal polynomial over $K(a_j)$. Since $\partial h=0$, the coefficientwise derivative has smaller degree and must be zero; the rational-function coefficients are derivative constants and belong to $K$.

Now $a_j$ remains transcendental over $K(h)$. Hence
\[
 H(a_j,\lambda a_j+h)=0
 \quad\Longrightarrow\quad H(T,\lambda T+h)\equiv0.
\]
In the original section $h=b_j-\lambda a_j$ and the normalized coefficients are analytic and finite at the incidence point, so this polynomial identity specializes there. Its intercept is real and its line passes through the chosen actual pair. Normalization ensures that $H$ does not vanish identically on specialization. This proves Lemma~\ref{lem:curve}.

\subsection{Why the forced line is the clock comparison}\label{app:clock-graph}
For polynomial clocks use $H(X,Y)=P(X)-Q(Y)$. After combining the constant terms and normalizing one coefficient, degrees at most $m,n$ require at most $m+n$ free slots. The specialized identity
\[
 P(T)=Q(\lambda T+h)
\]
and positive derivatives at the actual nonnegative match give $\lambda>0$. At any other nonnegative match $(a,b)$, if $\lambda a+h<0$, then $a<-h/\lambda$ and
\[
 P(a)<P(-h/\lambda)=Q(0)\le Q(b),
\]
which is impossible. Otherwise injectivity of $Q$ gives $b=\lambda a+h$. Thus the same affine relation holds at every match even if $P(X)-Q(Y)$ is reducible.

For general Nash clocks, use the actual graph of $Q^{-1}\circ P$ on its connected domain, rather than an arbitrary polynomial containing it. Its real Zariski closure is an irreducible curve: substitution into analytic functions on the connected interval has a prime vanishing ideal. A line factor of that irreducible defining polynomial is the whole curve. The actual graph is one connected branch because the increasing clocks are injective and have half-line ranges; any match at an endpoint lies on its closure by continuity. This is why the complexity budget belongs to the actual comparison graph. Once the filters give $\lambda=1,h=0$, analytic continuation on the positive half-line and continuity at zero give $P=Q$ everywhere.

\section{Details of the elementary affine test}\label{app:affine}
\subsection{Rational independence without the logarithm-field argument}
Fix one lifted source. Its orbit centers are distinct by freeness. On $\Hh^2$ minus a finite set of these centers, a finite integer-weighted sum of their distance functions is real analytic. This punctured plane is connected. If a nontrivial such sum vanished on an open set, analytic continuation would make it vanish everywhere off the centers. Restricting to a geodesic through a center with nonzero coefficient gives a derivative jump in that one distance function while every other summand is smooth, a contradiction. Every nontrivial integer relation therefore has a null zero set. Countably many finite relations and Fubini yield rational independence of all distinct host times for almost every port pair on each fixed metric. This proof supplies no Kummer characters.

\subsection{The cone condition and the offset polynomial}
The signed maximal-minor vector of the three-by-four matrix in Section~\ref{sec:affine} is
\[
 (D_0,-D_1,D_2,-D_3).
\]
If the rank is three, its kernel is that line, and the rank-one cone condition on $(w,1,-\tau w,-\tau)$ gives \eqref{eq:eliminant}. At lower rank every $D_k$ vanishes, so the same necessary condition remains valid without division. The supplied exact sparse-polynomial control expands the determinant identity and verifies its $680$ nonzero terms and the displayed nonzero rational specialization. Interchanging $x_i$ and $x_i^{-1}$ permutes the two outer and the two middle columns, giving the stated oddness in $s$.

For a fixed rate write
\[
 A_i=O_i(x),\quad B_i=O_i(x^{-1}),\quad
 C_i=M_i(x),\quad D_i'=M_i(x^{-1}).
\]
The first two rows require
\begin{equation}\label{eq:offsetpoly}
 (wA_0+B_0)(wC_1+D_1')-
 (wA_1+B_1)(wC_0+D_0')=0.
\end{equation}
This quadratic cannot be identically zero. All $C_i,D_i'$ are nonzero for increasing positive $x_i$. If the leading and constant coefficients vanished, they would give common ratios
\[
 t_+=A_0/C_0=A_1/C_1,\qquad
 t_-=B_0/D_0'=B_1/D_1'.
\]
The middle coefficient would then force $t_+=t_-$, because
\[
 D_i'/C_i=-1/(x_{i+1}x_{i+2})
\]
differs between the two rows. Equality of the plus and minus ratios in row zero gives $x_0x_3=x_1x_2$. Since $s>0$, this is the forbidden rational relation $a_0+a_3=a_1+a_2$. Therefore \eqref{eq:offsetpoly} has at most two positive roots $w$, each giving one offset $h=\frac12\log w$.

The control also plants an off-axis Fermi chain with a nonzero offset and irrational rate, and verifies that the eliminant vanishes in a finite radical algebra. Conversely, arithmetic-progression host times on an axis admit every positive affine rate compatible with physical nonnegative times. These controls distinguish a necessary algebraic test from an exact guest-construction procedure.

\section{Arithmetic catalogue and reproducible certificates}\label{app:benchmark}
The computations in Section~\ref{sec:certificates} are retained source controls. Their new replay during manuscript preparation checked reproducibility, not genericity or the complete analytic proofs. The supplied source and expected outputs are in \texttt{controls/dre9/}; a single standard-library runner is provided.

\subsection{A closed reference and an exhaustive finite prefix}
The certificates in this appendix test orientable guests of diameter at most
$D=\log12$. The arithmetic reference is independently orientable; that fact
does not remove the guest assumption.
Let $J_0=\operatorname{diag}(-3,1,1)$, and take the determinant-one, future-preserving integral isometries congruent to the identity modulo $m=53$. The rational quadratic form is anisotropic: a primitive solution of $x_1^2+x_2^2=3x_0^2$ would, modulo three, make both spatial coordinates and then $x_0$ divisible by three. The arithmetic-lattice theorem and anisotropy compactness criterion therefore give a compact quotient; see Bergeron, Millson and M{\oe}glin~\cite[\S1.3]{bergeron2017}. The congruence subgroup is torsion-free: if a nonidentity element $I+p^sY$ with $Y\not\equiv0\pmod p$ had prime order, expansion modulo $p^{s+1}$ first forces that order to be $p$, and expansion modulo $p^{s+2}$ leaves a nonzero $p^{s+1}Y$ term for odd $p$. Any finite-order element would have a nonidentity prime-order power.

Set
\[
 h=\frac15,\qquad k=\frac17,\qquad t_0=h^2+k^2,\qquad
 (U,V,W)=\frac{(3+t_0,6h,6k)}{3-t_0}.
\]
The ports are $v=(1,0,0)/\sqrt3$ and $u=(U,V,W)/\sqrt3$ in the $J_0$ hyperboloid; $3U^2-V^2-W^2=3$ and $U<5/4$. A deck matrix with first column $(p,q,r)^{\mathsf T}$ gives
\[
 C=\cosh d(u,Gv)=pU-\frac{qV+rW}{3}.
\]
For the gate $B=10\log12$ and $E=101/100$, an eligible host mark for a rate $s\ge2$ obeys $2a\le B+\log E$. Since $d(u,v)<\log2$, its first entry satisfies the safe bound
\[
 p=\cosh d(v,Gv)<\cosh\!\left(\log(2\cdot12^5E)\right)<260000.
\]
Thus no word-length cutoff is used.

The first column obeys $3(p^2-1)=q^2+r^2$. Congruence gives $q=mQ$, $r=mR$ and $p\equiv1\pmod{m^2}$. For the first row $(p,a,d)$ write $a=mA$, $d=mH$ and
\[
 n=\frac{p^2-1}{3m^2},\qquad
 A^2+H^2=n,\qquad Q^2+R^2=9n .
\]
For $p>1$, enumerate both finite circles. The remaining entries, for the matrix with rows $(p,a,d),(q,b,e),(r,c,f)$, are forced by
\[
 b=\frac{pAQ+HR}{3n},\quad
 c=\frac{pAR-HQ}{3n},\quad
 e=ra-pc,\quad f=pb-qa.
\]
The code checks integrality, every Gram equation, determinant one and all congruences. At $p=1$ the identity supplies the only first-column orbit value. Enumeration through the bound, followed by the eligible-radius test, yields $31$ genuine first columns and $28$ distinct hyperbolic cosines.

The eight added host times are
\[
 \log r,\qquad r\in\{2,7,31,129,581,2477,10711,48247\}.
\]
They are not claimed to be geometric arrivals. They are mixed into the sorted input without labels, and already fill the broad empty-gap opportunities in the doubled guest band. The integer scan examines $j=2,\ldots,87$; larger integers have no eligible positive center. Among $377015$ increasing five-subsets across those rates, seven survive seed/step pruning and a first-quartet test, but none satisfy both quartets with one admissible trace.

\subsection{Closed coverage of a continuum}
The continuous-rate control uses fixed-point scale $10^{34}$ and directed multiplication, reciprocals and integer-square-root bounds to enclose $e^{sa_i}$ on dyadic rate boxes. Monotonicity bounds all centers by endpoint enclosures; safe eligibility and step pruning use the left rate. Its $190$ closed terminal intervals tile $[2,6]$ with shared endpoints and no gaps. For $s\ge6$ only four centers can remain eligible, excluding a five-mark chain.

The code separately plants the true off-axis Fermi hyperbolic cosines
\[
 \frac{13}{12},\quad\frac{89}{36},\quad\frac{917}{108},\quad
 \frac{8801}{324},\quad\frac{81053}{972}.
\]
Taking host times $a_i=3b_i/8$ creates an exact rate $8/3$ match. Although the endpoint rates two and three are rejected at the smaller tolerance $\log(1001/1000)$, a closed box containing $8/3$ survives. This is a positive control for the necessary winding test, not a complete second compact quotient.

\subsection{The two-parameter quadratic box}
For \eqref{eq:quadraticbox}, the extra times $i\log2$, $1\le i\le17$, add sixteen distinct values because one duplicates existing clutter. Inverse clock times are enclosed by rational endpoints. Floating-point inversions only propose those endpoints; directed integer exponentials and a rational Taylor-tail bound verify every consequential inequality. The full coefficient rectangle is covered by four closed rectangles obtained by bisecting both parameters.

The code also proves that $26\log12<65$ and that the entire transformed gate with its $10^{-4}$ recorder collar lies inside the already complete host prefix. Distinct-center enumeration is sound because $Q'\ge1/7$ and $g_D/7>2\cdot10^{-4}$. These assertions prevent an unrecorded target or a repeated center from invalidating the rejection.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.24\textwidth}X p{0.17\textwidth}@{}}
\toprule
Control & Purpose & Replayed output\\
\midrule
\texttt{PRIVATE\_ROWS.py} & Private-index filters, including $q=2$ and cosh ranks one/two & Exact match\\
\texttt{AFFINE.py} & Laurent eliminant and affine positive/adverse controls & Exact match\\
\texttt{call1/CERTIFY.py} & Rational trace interval primitive and level-three example & Exact match\\
\texttt{call1/ALL\_FOLDS.py} & Complete level-53 prefix and all-integer scan & Exact match\\
\texttt{CONTINUUM.py} & Closed cover of all real rates $s\ge2$ & Exact match\\
\texttt{NONLINEAR.py} & Entire two-parameter quadratic box & Exact match\\
\bottomrule
\end{tabularx}
\caption{All six stdout streams matched the retained outputs byte for byte. These Python checks use the standard library and are separate from the supplied Lean records.}
\end{table}

% Source: C179 cumulative, DRE2/call1/REPORT.md, Sections 1--4,
% specialized to surfaces; two-sided conclusion from DRE1, Sections 1--3.
% Editorial exposition only. No new theorem, strengthening, or Lean build.
\section{Calibrated geometry from a contained guest gate}\label{app:cover}

Clock recovery and recovery of the quotient require different witnesses.
The following calibrated result records the geometric implication used
after the clocks agree. All lengths in this appendix are physical lengths
in curvature $-1$ units. Write
\[
 A=\{d(u,\gamma v):\gamma\in\Gamma\},\qquad
 B=\{d(u',\lambda v'):\lambda\in\Lambda\},
\]
for the distinct arrival sets of two closed hyperbolic surfaces. Neither
surface is assumed orientable. A pointed covering is a finite Riemannian
covering carrying the two guest ports to the two host ports, with a possible
interchange of their order.

\begin{proposition}[Calibrated one-sided recovery]\label{prop:calibrated-cover}
For each fixed closed hyperbolic host surface, there is a conull set of
host port pairs with the following property. Let the guest be any closed
hyperbolic surface with arbitrary ports and diameter at most $D>0$.
Either of the conditions
\[
 B\cap[0,171D]\subseteq A,
 \qquad
 B\cap[a,a+344D]\subseteq A\quad(a\geq0)
\]
implies a pointed covering from the guest to the host. Conversely, a pointed
covering gives $B\subseteq A$. The host requires no diameter bound in this
one-sided statement.
\end{proposition}

The proof below retains the finite algebra argument: membership of short
word values is promoted first to Lorentz identities, and only subsequently
to a group inclusion. The initial scalar correspondence need not be
injective as a real-linear map.

For use with the clock theorem, the comparison must first be reduced to
the same physical units. Equality of clocks then turns recorded inclusion
into the calibrated inclusion in Proposition~\ref{prop:calibrated-cover},
provided the separately stated geometric interval is present. The shorter
clock interval alone does not guarantee this word patch. These are
uniqueness implications for exact arrival sets. The proof does not assign
observed peaks to words, construct a numerical inverse, or give a tolerance
for deciding an exact covering from nearby timestamp lists.

\subsection{Generic scalar evaluation and a finite guest patch}

Use the future unit hyperboloid in $\R^3$ and put
$J=\operatorname{diag}(-1,1,1)$. In fixed host coordinates define
\[
 f(X)=-u^{\mathsf T}JXv,
 \qquad f'(Y)=-u'^{\mathsf T}JYv'.
\]
Let $F$ be the field of real numbers algebraic over the field generated by
$\Q$ and the entries of the host deck matrices. It is countable and
relatively algebraically closed in $\R$. For every nonzero
$X\in M_3(F)$, the function $-u^{\mathsf T}JXv$ is a nonzero real analytic
function on the product of the two hyperboloids: each hyperboloid spans
$\R^3$. Excluding the countable union of its zero sets makes
$f:M_3(F)\to\R$ injective. This conull condition descends in local lift
charts and is invariant under independent host deck changes of the lifts.
Put $U=f(M_3(F))$, so $\dim_F U=9$.

For any finite symmetric generating alphabet of $\Lambda$, let
$\mathcal B_k$ be its word ball, including the identity. We first prove
that
\begin{equation}\label{eq:cover-patch}
 f'(\mathcal B_{85}t)\subseteq f(\Gamma)
 \quad\text{for some }t\in\Lambda
\end{equation}
implies a pointed covering. Replace $v'$ by $tv'$ to remove the translate;
this changes a lift, not a quotient port or its complete arrival set.

The real span of a closed hyperbolic surface lattice is $M_3(\R)$.
One may use Borel density~\cite{borel1960} on its orientation-preserving subgroup and the
full matrix span of $\mathrm{SO}^+(2,1)$. The latter follows directly from
independently rotated boosts: their normalized limits are all outer
products of two future null directions, and those directions span
$\R^3$. In particular the row orbit of $-u'^{\mathsf T}J$ and the column
orbit of $v'$ span their respective three-dimensional spaces. Reachable
word spans, a standard finite-representation device also used in weighted-automaton equivalence~\cite[Proposition~3.1]{kiefer2013}, grow strictly until their first plateau, after which
multiplication by the generators preserves them. Thus bases of these two
orbits can be chosen using words $h_i,k_j$ of length at most two.

The coordinate map
\[
 Y\longmapsto\bigl(f'(h_iYk_j)\bigr)_{i,j=1}^3
\]
is injective on real matrices. For $Y\in\mathcal B_{81}$ its nine
coordinates belong to $U$, by \eqref{eq:cover-patch}. Hence
$\dim_F\operatorname{span}_F\mathcal B_{81}\leq81$. Starting from the
identity at dimension one, strict increases through all 81 steps would
give dimension at least 82. Once a span stays fixed for one step, it is
stable under the generators. Thus
\[
 V'=\operatorname{span}_F\Lambda
   =\operatorname{span}_F\mathcal B_{81}
\]
is a finite-dimensional unital $F$-algebra, and $f'(V')\subseteq U$.

For $g\in\Lambda$, left multiplication by $g$ on $V'$ satisfies a monic
polynomial over $F$. Applying that polynomial to the identity shows that
$g$ itself satisfies it. Its eigenvalues, and therefore its real trace,
are algebraic over $F$; thus $\tr g\in F$. This holds for all products.
Choose nine elements $b_i\in\Lambda$ forming a real basis of $M_3(\R)$.
The matrix $(\tr(b_i b_j))$ is invertible by nondegeneracy of the trace
pairing, and all its entries lie in $F$. Solving against
$(\tr(gb_j))_j$ shows that every $g\in\Lambda$ has coordinates in $F$
in this basis. Consequently $\dim_F V'=9$, with the same basis valid over
both $F$ and $\R$.

Define $T_F=(f|_{M_3(F)})^{-1}f'$ on $V'$ and extend it using this real
basis to $T:M_3(\R)\to M_3(\R)$. Then
\begin{equation}\label{eq:cover-map}
 f(TY)=f'(Y)\quad\text{for all real }Y,
 \qquad T(\mathcal B_{85})\subseteq\Gamma.
\end{equation}
No rank assertion about $T$ has been made. Each entry of
$(TY)^{\mathsf T}J(TY)-J$ is a polynomial of degree at most two in the
nine entries of $Y$. The vector of all such monomials has dimension
$1+9+45=55$; right multiplication by a fixed generator acts linearly on
this vector. Its reachable span is therefore attained by depth $54$.
The polynomial identities in \eqref{eq:cover-map} extend to all of
$\Lambda$, and density then extends them to
$\mathrm{SO}^+(2,1)$. Hence $T$ maps that group into $O(2,1)$.

\subsection{The calibrated preserver cannot collapse}

Independently move each of the four timelike port vectors to the time
axis. After these left and right Lorentz coordinate changes, the map
becomes a real-linear map $L:M_3(\R)\to M_3(\R)$ satisfying
\[
 L(\mathrm{SO}^+(2,1))\subseteq O(2,1),\qquad
 (LX)_{00}=X_{00}.
\]
These changes are made after the field descent; their entries need not
belong to $F$.

For freely chosen unit vectors $x,y\in\R^2$, choose planar rotations on the
left and right of the boost independently. Their product $H$ satisfies $Hy=x$. With $c=\cosh r$, $s=\sinh r$, the rotating
boost is
\[
 g(r)=\begin{pmatrix}
 c&s y^{\mathsf T}\\
 s x&H+(c-1)xy^{\mathsf T}
 \end{pmatrix}.
\]
The spatial time column of $Lg(r)$ has norm $s$ and vanishes at $r=0$.
By linearity it has the form
$s(Bx+Cy)+(c-1)D(x,y)$. Dividing by $s$ and varying
$(c-1)/s=\tanh(r/2)$ shows, from the squared norm identity, that $D=0$.
Independent sign changes of $x,y$ then give
\[
 B^{\mathsf T}C=0,\quad B^{\mathsf T}B=bI,
 \quad C^{\mathsf T}C=(1-b)I,
 \quad 0\leq b\leq1.
\]
Every nonzero map here is an injective similarity. The same argument
applied to the time row gives maps $B',C'$ of the same kind.

Divide the boost by $c$ and let $r\to\infty$. Its limit is
$N(x,y)=(1,x)^{\mathsf T}(1,y)$. The Lorentz identities imply that
$LN$ has totally isotropic image, hence rank at most one; its $(0,0)$
entry is one. Its spatial block is therefore
\[
 (Bx+Cy)(B'x+C'y)^{\mathsf T}.
\]
But $LN$ is affine in each of $x$ and $y$ separately. Averaging the
expressions for $x$ and $-x$ would make
$(Bx)(B'x)^{\mathsf T}$ constant on the unit circle if both maps were
nonzero. Two independent directions and injectivity make that impossible.
Similarly $C$ and $C'$ cannot both be nonzero. The two output factors
must therefore use different input variables, in either order. Their
coefficients are orthogonal maps. Since the tensors $N(x,y)$ span
$M_3(\R)$, there exist $A,B\in O(2)$ such that, on all matrices,
\[
 LX=\operatorname{diag}(1,A)X\operatorname{diag}(1,B)^{\mathsf T},
\]
or the same formula with $X^{\mathsf T}$ in place of $X$. In particular
$L$, and hence $T$, is invertible. This is a conclusion of calibration
and the Lorentz equations, not an assumed property of scalar matching.

\subsection{Group inclusion, ports, and acquisition}

Undoing the coordinate changes, and writing
$X^*=JX^{\mathsf T}J$, gives
\[
 TX=AXA^{-1}C_0
 \quad\text{or}\quad
 TX=AX^*A^{-1}C_0,
 \qquad C_0=T(I)\in\Gamma,
\]
with $A$ future Lorentz. The identity and symmetric generators in
\eqref{eq:cover-map} imply $A\Lambda A^{-1}\subseteq\Gamma$ after
cancelling $C_0$; in the second case use $g^*=g^{-1}$. Both quotients
have finite area, so the subgroup has finite index. The coefficient
identity $fT=f'$ identifies the rank-one functional tensors of the port
pairs. In the first case the transformed host lifts are
$(A^{-1}u,A^{-1}C_0v)$. Equality of the two decomposable tensors gives
their equality with $(u',v')$ up to reciprocal scalings, which future
unit normalization removes. The second case interchanges the ports.
This proves the pointed covering assertion from
\eqref{eq:cover-patch}.

To obtain that patch geometrically, choose guest lifts at distance at
most $D$. The Dirichlet tile centred at $v'$ lies in the $D$-ball, and
its finitely many side neighbours move $v'$ by at most $2D$ and generate
$\Lambda$. Thus each word of length at most $85$ has arrival length at
most $D+170D=171D$. For a late interval take a point on a ray from $v'$
at distance $a+172D$ and choose $tv'$ within $D$ of it, using the
$D$-density of the orbit. For each such word $w$,
\[
 \bigl|d(u',wtv')-(a+172D)\bigr|
 \leq d(w^{-1}u',v')+D\leq172D.
\]
The translated patch lies in $[a,a+344D]$. Its inclusion in the host
supplies \eqref{eq:cover-patch}. Conversely, projecting a guest segment
under a pointed covering gives a host segment of the same length.

\paragraph{The two-sided consequence.}
If both diameters are at most a common $D$, equality of complete calibrated
sets on $[0,171D]$, or on one band of width $344D$, supplies a translated
depth-$85$ patch from each model. Choose the two second-port lift changes
independently at the outset, so that both patches are unshifted, and make
the preceding construction of $f,f'$ and $T$ with these lifts. Full arrival
sets and the host generic evaluation property are unchanged by these deck
changes. Once $T$ is invertible, $T_F$ is a bijection from $V'$ to $M_3(F)$,
so $f'=fT_F$ is injective on $V'$. A reverse scalar match
$f(\gamma)=f'(\lambda)$ with $\lambda\in\Lambda$ therefore identifies
$\lambda=T_F^{-1}\gamma$ uniquely. Thus this same map satisfies
\[
T(\mathcal B^{\rm guest}_{85})\subseteq\Gamma,
\qquad T^{-1}(\mathcal B^{\rm host}_{85})\subseteq\Lambda.
\]
In the ordinary branch $T^{-1}Z=A^{-1}ZA(A^{-1}C_0^{-1}A)$; multiplying
on the right by $T^{-1}(I)^{-1}$ cancels its translate and gives
$A^{-1}\Gamma A\subseteq\Lambda$. In the adjoint branch on Lorentz
elements, $T^{-1}Z=A^{-1}C_0 Z^{-1}A$; multiplying on the left by
$T^{-1}(I)^{-1}$ gives $A^{-1}Z^{-1}A$. Symmetric generators again give
the same reverse group inclusion. The port calculation
then yields an isometry of the unordered doubly pointed surfaces.
One-sided containment alone supplies only the first inclusion and permits
a proper finite cover.

\clearpage
\begingroup
\small
\setlength{\bibsep}{3pt}

\par\medskip
\noindent\textbf{Later formal verification.} The Palomar registrations and merged Lean Pool contributions for Pass B2 cover Theorem~1 (quadratic-clock synchronization, with the Lean quotient-area model) and the Appendix~E geometry package. The latter covers the joined clock-to-geometry result, the standalone Proposition~8 extension, the presented cover converse and the two-sided pointed isometry. The clock windows are $26D$ and $50D$. The separate geometry windows are $171D$ and $344D$. \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000067&version=1}{Palomar PALOMAR-2026-12-06-000067 v1}, \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-07-000060&version=1}{Palomar PALOMAR-2026-12-07-000060 v1}, \href{https://github.com/LeanPool/lean-pool/pull/1219}{Lean Pool \#1219}, \href{https://github.com/LeanPool/lean-pool/pull/1235}{Lean Pool \#1235}.

\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}